\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,margin=1.12in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A rank criterion for divisor counts of polynomial values},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\one}{\mathbf 1}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathcal D}
\newcommand{\I}{\mathcal I}
\newcommand{\V}{\mathcal V}
\newcommand{\T}{\mathcal T}
\newcommand{\Sset}{\mathcal S}
\newcommand{\E}{\mathbb E}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\spanQ}{span_{\mathbb Q}}
\allowdisplaybreaks[2]
\title[Divisor counts of polynomial values]{A rank criterion for divisor counts\\ of polynomial values}
\author{Rui Hao}
\dedicatory{\upshape This is the second paper in the series \emph{Complex Geometry of Integers}.}
\date{}
\begin{document}
\begin{abstract}
Let \(F_1,\ldots,F_m\) be nonconstant polynomials taking positive
integer values at all sufficiently large integers. We fix the valuations
of their irreducible factors at finitely many exceptional primes.
On each resulting stratum, a collection of counts \(\tau(F_i(n))\)
determines another count exactly when the corresponding row of a
factor--multiplicity incidence matrix belongs to the rational span of the
observed rows. A rank increase of \(r\) yields arbitrarily large
\(r\)-dimensional geometric grids of target counts at common observed
values. Every point recurs infinitely often, even with finitely many
power sums of the prime exponents held constant throughout the grid.
The Zariski closure of the joint counts in the complex torus is a
translate of the subtorus defined by the incidence matrix.
\end{abstract}
\maketitle

\section{Divisor counts on a valuation stratum}

Write \(\tau(k)=\prod_{p\mid k}(1+v_p(k))\) for the number of positive
divisors of \(k\in\N=\{1,2,\ldots\}\). For example,
\(\tau(n)\) and \(\tau(n+1)\) determine \(\tau(n(n+1))\) by
multiplicativity. Replacing \(n\) in the product by \(n^2\) introduces
the factors \(1+2v_p(n)\). We obtain geometric progressions of arbitrary
finite length among the values of \(\tau(n^2(n+1))\) with both
original counts constant on each progression.

Assume the nonconstant \(F_1,\ldots,F_m\in\Q[X]\) take positive integer values at all sufficiently large integers. Write
\begin{equation}\label{eq:factor}
 F_i=c_i\prod_{a=1}^u Q_a^{d_{ia}},\qquad c_i\in\Q_{>0},
 \quad d_{ia}\in\Z_{\ge0}.
\end{equation}
The \(Q_a\) are the distinct primitive irreducible factors in
\(\Z[X]\) with positive leading coefficient. Write
\(D=\sum_a\deg Q_a\), counting each distinct factor once.
Fix a modulus \(R\ge1\) and a finite set \(\B\) of primes containing
\begin{itemize}
\item all primes at most \(D\) and all prime divisors of \(R\),
\item the primes in the numerators or denominators of the \(c_i\),
\item all primes dividing a leading coefficient or discriminant of a
\(Q_a\), or a resultant of two distinct \(Q_a\).
\end{itemize}
Choose \(n_0\in\Z\) with all \(F_i(n_0)\) positive integers and
\(Q_a(n_0)\ne0\) for every \(a\). We work with \(n\) in the stratum
\begin{equation}\label{eq:stratum}
 \Sset=\{n\in\Z:n\ge N_0,\ n\equiv n_0\pmod R,\ 
    v_p(Q_a(n))=v_p(Q_a(n_0))\ \text{for all }a,\ p\in\B\},
\end{equation}
where \(N_0\) ensures integrality and positivity of all \(F_i(n)\) and
positivity of all \(Q_a(n)\). The stratum contains the tail of a
progression through \(n_0\). At each \(p\in\B\) take a modulus exponent
at least \(v_p(R)\) and greater than every \(v_p(Q_a(n_0))\).

Use one column for each distinct pair of a factor and a positive
multiplicity occurring in \eqref{eq:factor}. Thus
\[
 \I=\{(a,d):d=d_{ia}>0\ \text{for some }i\},\qquad
 A_{i,(a,d)}=\one_{\{d_{ia}=d\}} .
\]
Write \(A_i\) for row \(i\) and \(A_{\V}\) for the submatrix indexed
by a set of observed rows \(\V\). Define
\[
 T_i(n)=\tau(F_i(n)),\qquad C_i=\prod_{p\in\B}(1+v_p(F_i(n_0))).
\]
For \(k\ge2\), the quantity \(\tau(k)-2\) counts divisors strictly between \(1\) and \(k\). For \(H\in\Z_{\ge0}\) put
\(\Sset_H=\{n\in\Sset:T_i(n)-2\ge H\ \text{for every }i\}\).
A target \(T_i\) is \emph{determined} by the observed counts on
\(\Sset_H\) if equality of all observed counts for two parameters in
\(\Sset_H\) implies equality of their target counts. The determining function can be arbitrary.

\begin{theorem}\label{th:rank}
For every stratum \eqref{eq:stratum} and every integer \(H\ge0\), the
following assertions hold.
\begin{enumerate}
\item A count \(T_i\) is determined by \((T_v)_{v\in\V}\) on
\(\Sset_H\) if and only if \(A_i\in\spanQ\{A_v:v\in\V\}\).
\item For a disjoint set of target indices \(\T\), put
\[
 r=\rank_{\Q} A_{\V\cup\T}-\rank_{\Q} A_\V .
\]
Choose any \(r\) target rows \(i_1,\ldots,i_r\) independent modulo the
span of the observed rows. For each integer \(L\ge1\) there are common observed
values, positive integers \(b_1,\ldots,b_r\), and multiplicatively
independent rational numbers \(\lambda_1,\ldots,\lambda_r>1\) such that
every point of
\begin{equation}\label{eq:grid}
 \prod_{\ell=1}^r \{b_\ell\lambda_\ell^z:0\le z\le L,\ z\in\Z\}
\end{equation}
occurs as \((T_{i_\ell}(n))_{\ell=1}^r\) at those observed values
for infinitely many \(n\in\Sset_H\). No larger set of targets admits
a Cartesian product with two or more distinct values on each axis at
common observed values.
\item The Zariski closure of \(\{(T_i(n))_{i=1}^m:n\in\Sset_H\}\)
in \((\C^\times)^m\) is the translate
\begin{equation}\label{eq:closure}
 \left\{\left(C_i\prod_{\alpha\in\I}z_\alpha^{A_{i,\alpha}}\right)_{i=1}^m:
                       z\in(\C^\times)^\I\right\}.
\end{equation}
Its dimension is \(\rank_{\Q}A\).
\end{enumerate}
\end{theorem}

The observed values in part~2 may depend on \(L\). This qualification
is essential even for \(F_1(n)=n,\ F_2(n)=n^2\). Their rows are
independent, yet \(\tau(n^2)\le\tau(n)^2\) bounds each fiber of the
first count. The proof also allows auxiliary data to be held constant.
For \(j\in\Z_{\ge0}\) write
\[
 M_j(k)=\sum_{p\mid k}v_p(k)^j.
\]
Thus \(M_0=\omega\) counts distinct prime factors and \(M_1=\Omega\)
counts prime factors with multiplicity.

\begin{corollary}\label{cor:mom}
For each fixed integer \(h\ge0\) the grid in Theorem~\ref{th:rank} can be
realized with common values of \(M_j(F_i(n))\) for every \(i\) and
\(0\le j\le h\). Given these additional observations, the criterion
in part~1 is unchanged.
\end{corollary}

\subsection*{Relation to results on prescribed values}
Eberhard \cite{Eberhard} proved that every positive rational occurs
infinitely often as \(\tau(n+1)/\tau(n)\).
For integral linear forms \(L_i\) of positive slope with distinct roots,
Zheng's preprint \cite[Theorems 1 and 2]{Zheng} gives fixed positive
integers \(K,C\) for which all prescriptions
\[
 \tau(L_i(n))=K2^{t_i}u_i,\qquad \omega(L_i(n))=C+t_i
 \quad(u_i\ge1,\ t_i\ge0)
\]
with integral parameters occur infinitely often. For that class of
forms, taking \(t_i=0\) already supplies arbitrarily large grids with a
fixed multiplier. A second preprint \cite{ZhengQ} treats recurring
ratios and equalities for \(n\) and certain quadratic values, including
\(n^2+1\). Theorem~\ref{th:rank} allows arbitrary degrees, shared
irreducible factors and different powers of the same factor. The
conclusion classifies functional dependence and gives finite grids with
ratios chosen in the proof. A classification of prescribed ratios for general polynomial pairs
would require additional arguments.

\subsection*{The necessary relations}
For \(n\in\Sset\), a prime outside \(\B\) divides at most one
\(Q_a(n)\), by the resultant condition. Define
\begin{equation}\label{eq:Z}
 Z_{a,d}(n)=\prod_{\substack{p\notin\B\\p\mid Q_a(n)}}(1+d\,v_p(Q_a(n))).
\end{equation}
Then
\begin{equation}\label{eq:mono}
 T_i(n)= C_i\prod_{\alpha\in\I} Z_\alpha(n)^{A_{i,\alpha}}.
\end{equation}
If \(b A_i=\sum_{v\in\V} b_v A_v\) with \(b>0\) and all coefficients
integral, then
\((T_i/C_i)^b=\prod_{v\in\V}(T_v/C_v)^{b_v}\).
The unique positive root gives the asserted determination.
Any dependence of target rows modulo the observed rows similarly fixes
a monomial with at least one nonzero target exponent. Two distinct
values of that target with all other selected coordinates fixed would
contradict the relation. The remaining task is to realize independent
variations of the quantities in \eqref{eq:Z} by actual integers.

\section{An elementary sieve with bounded local obstructions}

We give both sieve estimates to keep the dependence of the number of
possible exponent patterns explicit. For each prime \(p\), prescribe
\(\rho(p)\) forbidden residues modulo \(p\), with
\(0\le\rho(p)\le D\) and \(\rho(p)<p\). Let \(S(Y,z)\) count the integers
in any interval of \(Y\) consecutive integers avoiding every forbidden
class for \(p\le z\).

\begin{lemma}\label{lem:sieve}
There is an \(\eta_D\in(0,1)\) such that for \(z=Y^{\eta_D}\) and
all sufficiently large \(Y\),
\[
 S(Y,z)\asymp_D Y\prod_{p\le z}(1-\rho(p)/p)
          \gg_D Y(\log Y)^{-c_D}
\]
for a constant \(c_D>0\). If \(\rho(p)=2\) outside a fixed finite set
of primes, then \(S(Y,z)\ll Y/(\log Y)^2\), with the implied constant
also depending on that set.
\end{lemma}

\begin{proof}
Group the primes into the nonempty sets
\(\mathcal P_i=\{p:z^{2^{-i-1}}<p\le z^{2^{-i}}\}\), \(i\ge0\).
There are \(O(1+\log\log z)\) groups. For \(U\ge2\),
\[
 \frac U2\sum_{p\le U}\frac{\log p}{p}
 \le\sum_{p\le U}\lfloor U/p\rfloor\log p
 \le \log(\lfloor U\rfloor!)\le U\log U.
\]
It follows that \(\sum_{p\in\mathcal P_i}\rho(p)/p\le 4D=:B\).
In the model of independent hits of probabilities \(\rho(p)/p\), the
probability \(P_i\) of avoiding group \(i\) is at least \(b_D>0\).
For \(p>2D\) use \(\log(1-x)\ge-2x\) on \([0,1/2]\), and for
\(p\le2D\) use \(1-\rho(p)/p\ge1/p\).

Let \(N_i\) be the number of hits in group \(i\), and put
\(I_i=\one_{\{N_i=0\}}\). For a sufficiently large even \(m_0\) set
\(m_i=m_0+2i\). The Bonferroni bounds are
\[
 L_i=\sum_{j=0}^{m_i-1}(-1)^j\binom{N_i}{j}
 \le I_i\le U_i=\sum_{j=0}^{m_i}(-1)^j\binom{N_i}{j}.
\]
These inequalities follow from the alternating binomial identity.
Since \(0\le I_i\le U_i\), telescoping gives
\begin{equation}\label{eq:sandwich}
 \prod_i U_i-\sum_i (U_i-L_i)\prod_{j\ne i}U_j
      \le\prod_i I_i\le\prod_i U_i .
\end{equation}
In the independent model
\(\E(U_i-L_i)=\E\binom{N_i}{m_i}\le B^{m_i}/m_i!\) by expanding over
subsets. Choose \(m_0\) with
\(\sum_{i\ge0}B^{m_i}/(b_D m_i!)<1/2\).
Since \(P_i\le\E U_i\le P_i+B^{m_i}/m_i!\), independence across
groups bounds the expectations of the outer expressions in
\eqref{eq:sandwich} below by \(\frac12\prod_i P_i\) and above by
\(e^{1/2}\prod_i P_i\), respectively.

For the actual integers, expand either outer expression as a linear
combination of simultaneous hits at squarefree moduli \(q\).
The coefficient magnitudes are at most one plus the number of groups.
Each occurring modulus satisfies
\(q\le z^{\sum_{i\ge0}m_i2^{-i}}=z^{2m_0+4}\).
Writing \(\rho(q)=\prod_{p\mid q}\rho(p)\), the Chinese remainder
theorem gives \(Y\rho(q)/q+O(\rho(q))\) hits. The main terms reproduce
\(Y\) times the independent expectations. Since \(\rho(q)\le q\), the
total error is \(O((1+\log\log z) z^{2(2m_0+4)})\). Choose
\(2\eta_D(2m_0+4)<1/2\). The product \(\prod_i P_i\) is at least
a fixed negative power of \(\log Y\) by the group count, so the error
is negligible. Finally, for the upper bound with two forbidden classes,
use \(1-2/p\le(1-1/p)^2\) and
\(\prod_{p\le z}(1-1/p)^{-1}\ge\sum_{n\le z}1/n\), absorbing the
exceptional primes into the constant.
\end{proof}

\section{Separating the multiplicities of one factor}\label{sec:sep}

A prime with exact exponent \(e\) in \(Q_a(n)\) contributes \(1+de\)
to \(Z_{a,d}\) for every relevant \(d\). We construct two finite
multisets of exponents for each \(d\). Replacing one by the other
changes just the coordinate of that multiplicity. The ratio of change
is common to all \(d\), which will permit cancellation in any integral
linear combination of columns.

For a multiset \(P\) of positive integers put
\(f_j(P)=\prod_{e\in P}(1+je)\), counting repetitions.

\begin{lemma}\label{lem:sep}
Let \(\D\) be a nonempty finite set of positive integers, and let
\(h\ge0\) be an integer. There exist a rational number \(\lambda>1\)
and pairs of finite multisets \(P_d^+,P_d^-\) for \(d\in\D\) such that
\begin{equation}\label{eq:sep}
 \frac{f_j(P_d^+)}{f_j(P_d^-)}
      =\lambda^{\one_{\{j=d\}}}\quad(j\in\D),\qquad
 \sum_{e\in P_d^+}e^k=\sum_{e\in P_d^-}e^k\quad(0\le k\le h).
\end{equation}
The construction supplies any finite number of such systems with
multiplicatively independent ratios.
\end{lemma}

\begin{proof}
Put \(M=\lcm_{d\in\D}d\). By the prime number theorem in arithmetic
progressions for this fixed modulus \cite[Theorem 5.10]{Kedlaya},
there are
\[
 (1+o(1))\frac{Y}{2\varphi(M)\log Y}
\]
primes \(p\in(Y/2,Y]\) with \(p\equiv1\pmod M\). For each such prime
set \(e_{p,d}=(p-1)/d\). Fix a small \(\delta>0\). Discard \(p\)
if, for some ordered pair \(j\ne d\) in \(\D\), the number
\(1+j e_{p,d}\) has a prime divisor \(\ell>\delta Y\).

For fixed \(j,d\) a discarded prime satisfies
\[
       jp+d-j=b\ell,\qquad 1\le b\ll_{\D}\delta^{-1}.
\]
For fixed \(b\), sieve the integer variable \(p\) up to \(Y\).
At primes \(q\) outside the finite set dividing \(2bj(d-j)\), forbid
\(p\equiv0\) and \(jp+d-j\equiv0\pmod q\). These residue classes are
distinct. At the exceptional primes forbid no class. Since both
\(p>Y/2\) and \(\ell>\delta Y\) exceed \(Y^{\eta_2}\) for large \(Y\),
each solution survives. Lemma~\ref{lem:sieve} with \(D=2\) bounds the
total number discarded by \(O_{\D,\delta}(Y/(\log Y)^2)\).

Use the remaining primes as columns of an integer matrix. For each
ordered pair \(j\ne d\) and each prime \(\ell\le\delta Y\), include
the row \(v_\ell(1+j e_{p,d})\). Also include the rows \((p-1)^k\)
for \(0\le k\le h\). There are at most
\(|\D|(|\D|-1)\pi(\delta Y)+h+1\) rows. Choose \(\delta\) small enough
that \(|\D|(|\D|-1)\delta<1/(4\varphi(M))\), then choose \(Y\) large.
The prime number theorem gives more columns than rows. A nonzero
integer vector \((u_p)\) in the kernel has both signs by the constant
row. Unique factorization gives \(\lambda=\prod_p p^{u_p}\ne1\),
and changing all signs permits \(\lambda>1\).

For each \(d\), place \(|u_p|\) copies of \(e_{p,d}\) in \(P_d^+\)
or \(P_d^-\) according to the sign. For \(j=d\) the factor is exactly
\(p\). For \(j\ne d\) all prime divisors are represented by the
valuation rows, so the ratio is one. The power rows give the second
identity in \eqref{eq:sep} after division by \(d^k\).
Repeating with disjoint intervals \((Y/2,Y]\) gives ratios with
pairwise disjoint nonempty prime supports, proving independence.
\end{proof}

\section{Realization on arithmetic progressions}

\subsection{Exact valuations and the remaining factors}

Each \(Q_a\) has roots modulo infinitely many primes. Indeed, if the
prime divisors of its nonzero values lay in a finite set with product
\(P\), take \(t\in\Z\) with \(Q_a(t)=c\ne0\). The polynomial
\(Q_a(t+cPX)/c\) has integer coefficients, constant term one, and
all nonconstant coefficients divisible by \(P\). A value of absolute
size greater than one supplies a prime divisor outside the set.

For \(p\notin\B\) each root of \(Q_a\) modulo \(p\) is simple and is
a root of no other \(Q_b\). A root \(x\) modulo \(p^j\), \(j\ge1\),
satisfies
\[
 Q_a(x+p^j t)\equiv Q_a(x)+p^jt Q'_a(x)\pmod{p^{j+1}}.
\]
Exactly one choice of \(t\bmod p\) lifts the root. Thus for any
prescribed \(e\ge1\) we can lift to level \(e\) and then choose a
nonlifting digit. The resulting class modulo \(p^{e+1}\) enforces
\(v_p(Q_a(n))=e\) and \(v_p(Q_b(n))=0\) for \(b\ne a\).

\begin{lemma}\label{lem:patterns}
For each \(a\) prescribe any finite multiset \(P_a\) of positive
exponents. They can be enforced on distinct primes outside \(\B\)
on a progression \(n=b+Mt\) in \(\Sset\) for all large \(t\).
Let \(D_a\) be the product of the fixed prime powers of \(Q_a\)
at \(\B\) and at all the prescribed primes. Then
\[
 H_a(t)=Q_a(b+Mt)/D_a\in\Z[t].
\]
There is a finite set of possible tuples of exponent multisets, depending
only on \(D\) and \(u\), with the following property. For every
sufficiently large \(X\), one such tuple occurs for the \(H_a(t)\)
simultaneously at
\[
      \gg_{b,M,(Q_a)} X/(\log X)^{c_D}
\]
parameters \(n\in[X,2X)\) on the progression. The tuple may depend
on \(X\).
\end{lemma}

\begin{proof}
Use a fresh prime for each occurrence of an exponent, and combine the
classes just constructed with the progression through \(n_0\) from
\eqref{eq:stratum} by the Chinese remainder theorem. Choose the
modulus \(M\) supported on exactly these primes and \(\B\), with its
valuation at each prime strictly above every fixed exponent there.
Then \(D_a\mid M\) and \(D_a\mid Q_a(b)\), proving integrality of
\(H_a\) by expansion. Each \(H_a(t)\) is a unit at every prime
dividing \(M\) for all integers \(t\).

At \(p\nmid M\), substitution of \(b+Mt\) is invertible modulo \(p\),
and division by \(D_a\) preserves roots. Thus the product of the
\(H_a\) has at most \(D<p\) roots. Apply Lemma~\ref{lem:sieve} to the
interval of \(Y=X/M+O(1)\) consecutive \(t\)'s corresponding to
\(X\le n<2X\). At \(\gg_D Y/(\log Y)^{c_D}\) of them each \(H_a(t)\)
has all prime factors greater than \(Y^{\eta_D}\). Once the progression
is fixed, for large enough \(X\) we also have
\(1\le H_a(t)\le Y^{D+1}\).
It follows that
\(\Omega(H_a(t))\le (D+1)/\eta_D\). Each multiset of prime exponents
is a partition of an integer bounded solely in terms of \(D\), including
the empty partition for \(1\). Choose the most frequent tuple of
such partitions. This gives the asserted lower bound.
\end{proof}

\subsection{A finite coloring argument}

We use the following form of the Gallai--Witt theorem. Given positive
integers \(s,L,c\), some \(K\) has the property that every coloring of
\(\{0,\ldots,K\}^s\) with at most \(c\) colors contains a monochromatic
set
\begin{equation}\label{eq:GW}
  \{y+g z:z\in\{0,\ldots,L\}^s\},\qquad g\in\N.
\end{equation}
Indeed, the Hales--Jewett theorem \cite{HJ} gives a word length \(N\)
such that every \(c\)-coloring of length-\(N\) words over the alphabet
\(\{0,\ldots,L\}^s\) contains a monochromatic combinatorial line.
Take \(K=NL\) and color a word by the color of the sum of its letters.
On a combinatorial line, a nonempty set of \(g\) positions carries
the same variable letter, and the remaining letters have a fixed sum
\(y\). Their sums give \eqref{eq:GW}.

\begin{proposition}\label{prop:directions}
Fix \(s,L\ge1\), \(h,H\ge0\) integral and
\(w_1,\ldots,w_s\in\Z^\I\).
There exist multiplicatively independent rational numbers \(\rho_1,\ldots,\rho_s>1\),
a positive integer \(g\), and positive integers \(Z_\alpha^0\)
such that for each \(z\in\{0,\ldots,L\}^s\),
\begin{equation}\label{eq:direction}
 Z_\alpha(n)=Z_\alpha^0
      \prod_{\ell=1}^s\rho_\ell^{g z_\ell(w_\ell)_\alpha}
           \qquad(\alpha\in\I)
\end{equation}
holds simultaneously for infinitely many \(n\in\Sset_H\).
All these realizations can be taken with the same \(M_j(F_i(n))\)
for \(0\le j\le h\) and all \(i\).
In fact there is one unbounded sequence of dyadic \(X\) along which
each point has \(\gg X/(\log X)^{c_D}\) realizations in \([X,2X)\).
The implicit constant may depend on the entire finite construction.
\end{proposition}

\begin{proof}
Take \(\D\) to be the set of positive \(d_{ia}\).
Use Lemma~\ref{lem:sep} to obtain \(s\) systems with ratios
\(\rho_\ell\) and exponent multisets \(P_{\ell,d}^{\pm}\).
The number of colors \(c\) is the number of tuples allowed by
Lemma~\ref{lem:patterns}. In particular \(c\) is independent of all
exponents that will be prescribed. Choose \(K\) as in \eqref{eq:GW}.

At each point \(t=(t_1,\ldots,t_s)\in\{0,\ldots,K\}^s\) prepare
exponent multisets for the \(Q_a\) as follows. First include \(B\)
copies of the exponent \(1\) for every factor, where \(2^B\ge H+2\).
Since each \(F_i\) has a nonconstant factor, these copies ensure the
lower bound on \(T_i\). For each \(\ell\) and \((a,d)\in\I\) put
\(b=(w_\ell)_{a,d}\). If \(b>0\), include in the multiset for \(Q_a\)
\[
   b t_\ell\ \text{copies of }P_{\ell,d}^+ \qquad\text{and}\qquad
   b(K-t_\ell)\ \text{copies of }P_{\ell,d}^- .
\]
For \(b<0\) use \(|b|\) and interchange \(+\) and \(-\).
For \(b=0\) include nothing. All unions count repetitions.
By \eqref{eq:sep} the prescribed contribution to \(Z_\alpha\) equals
\begin{equation}\label{eq:prescribed}
         B_\alpha\prod_{\ell=1}^s\rho_\ell^{t_\ell(w_\ell)_\alpha}
\end{equation}
for constants \(B_\alpha\) independent of \(t\), obtained at \(t=0\).
The power sums of the prescribed exponents of each \(Q_a\) are constant
through degree \(h\). In this step the primes defining \(\rho_\ell\)
specify ratios of divisor counts. The primes on which exponents are
imposed can all be chosen outside those finite supports.

Use Lemma~\ref{lem:patterns} at every \(t\), obtaining one progression
per point. For each sufficiently large dyadic \(X\), color each point
by one frequent residual tuple furnished by the lemma. The finite
collection of progressions permits one common threshold for \(X\)
and one positive lower-bound constant. Only finitely many colorings
occur, so one coloring recurs along an unbounded sequence of dyadic
\(X\). Apply \eqref{eq:GW} to that coloring.

Throughout the monochromatic set the residual contribution to every
\(Z_{a,d}\) is the same product of factors \(1+de\), with \(e\) ranging
over the common residual multiset for \(Q_a\).
Substitute \(t=y+g z\) in \eqref{eq:prescribed} and absorb the residual
contribution and the value at \(y\) into \(Z_\alpha^0\). This proves
\eqref{eq:direction} and the simultaneous lower bound. For an outside
prime of exponent \(e\) in \(Q_a\) with \(d_{ia}>0\), the exponent in
\(F_i\) is \(d_{ia}e\). Its \(j\)-th power contributes
\(d_{ia}^j e^j\), also for \(j=0\). The fixed valuations at \(\B\),
the matched power sums and the common residual multisets establish
the assertion about \(M_j\).
\end{proof}

\section{Proof of the criterion and the closure}

\begin{proof}[Proof of Theorem~\ref{th:rank} and Corollary~\ref{cor:mom}]
Choose a basis of the observed row space consisting of observed rows.
Adjoining \(A_{i_1},\ldots,A_{i_r}\) gives a linearly independent
family. If \(r\ge1\), the linear map defined by these rows over \(\Q\)
is surjective. Solving for the unit vector corresponding to \(i_\ell\)
and clearing denominators gives \(w_\ell\in\Z^\I\) with
\[
 A_v w_\ell=0\ (v\in\V),\qquad
 A_{i_j} w_\ell=m_\ell\one_{\{j=\ell\}},\quad m_\ell\in\N.
\]
Combining \eqref{eq:direction} and \eqref{eq:mono} gives the grid
\eqref{eq:grid} with \(\lambda_\ell=\rho_\ell^{g m_\ell}\) and the
observed counts constant. Positive integral powers preserve multiplicative
independence. A single target outside the observed span therefore takes
at least two values at common observed counts, even with the additional
power sums fixed. The necessary relations proved in Section~1 establish
the converse and maximality. When \(r=0\), the existence of a recurrent
tuple follows from Proposition~\ref{prop:directions} with one zero
direction.

For the closure, choose the standard coordinate vectors in \(\Z^\I\)
as the directions. The vectors \((Z_\alpha(n))_{\alpha\in\I}\) then
contain Cartesian grids of arbitrarily large side length with all
coordinates nonzero. A Laurent polynomial vanishing on these samples
becomes an ordinary polynomial after multiplication by a monomial.
Take a grid with more points per side than the degree in each variable.
Successive univariate interpolation forces the polynomial to vanish
identically. Hence the sample vectors are Zariski dense in
\((\C^\times)^\I\).

The monomial map defined by \(A\) has closed image of dimension
\(\rank_\Q A\). To see this, apply Smith normal form to \(A\).
Unimodular changes of rows and columns induce automorphisms of the
target and source tori, respectively. For the diagonal form each
nonzero diagonal entry induces a surjective power map on \(\C^\times\),
and the remaining output coordinates equal one. Multiplication by
\((C_i)\) translates this closed image. Zariski continuity and
\eqref{eq:mono} now yield \eqref{eq:closure}. The same proof uses
only vectors occurring infinitely often.
\end{proof}

\section{Examples and the role of the exceptional primes}

\subsection*{A repeated factor}
For \(F_1=X,\ F_2=X+1,\ F_3=X(X+1)\) and
\(F_4=X^2(X+1)\), use columns \((X,1),(X+1,1),(X,2)\). Then
\[
 A=\begin{pmatrix}
  1&0&0\\0&1&0\\1&1&0\\0&1&1
 \end{pmatrix}.
\]
The third row is the sum of the first two. Coprimality gives
\(T_3=T_1T_2\) even across strata. The fourth row increases rank by
one, proving the progression assertion in the introduction.
For an example of two simultaneous directions, take
\(Q=X^2+X+1\) and the three polynomials \(Q,Q^2,Q^3\).
Their matrix is the identity. On each stratum
\(\tau(Q(n)^2)\) and \(\tau(Q(n)^3)\) admit arbitrarily large
two-dimensional grids with a common value of \(\tau(Q(n))\) chosen
for each size. The argument uses only prime
divisors of values of \(Q\) and a bound on the number of residual
prime factors.

\subsection*{Combining different strata}
An increase in rank on a single stratum disproves determination on
any larger set containing it. In the other direction the constants
\(C_i\) must be compared whenever observed values coincide across strata.
Take \(F_1=X,\ F_2=2X\) with \(R=1\) and \(\B=\{2\}\).
The two rows coincide. On \(v_2(n)=e\) we have
\[
        T_2=\frac{e+2}{e+1}\,T_1.
\]
For distinct odd primes \(p,q\), the inputs \(2p\) and \(pq\) give
\((T_1,T_2)=(4,6)\) and \((4,8)\). Multiplying both inputs by the
same squarefree integer coprime to \(2pq\) scales every displayed
count by its divisor count. Thus the failure across strata persists
at every threshold \(H\).

\newpage
\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on the arithmetic and geometry of divisor counts, with a focus on which counts of polynomial values determine others.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, checks, organization and preparation of the English manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}